\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rank-Free Geometric Mordell-Lang for Trace-Zero Abelian Varieties},pdfauthor={Sayed Barez},
 pdfsubject={Uniformity for division hulls and computable bounds for rational points over
function fields},
 pdfkeywords={Mordell-Lang, trace, division points, rational points, uniformity, abelian varieties}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\newcommand{\Kb}{\overline K}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\divh}{\mathrm{div}}
\newcommand{\tor}{\mathrm{tors}}

\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Alb}{Alb}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\gon}{gon}

\DeclareMathOperator{\Aut}{Aut}

\allowdisplaybreaks[1]
\title{\LARGE Rank-Free Geometric Mordell--Lang\\[3pt]for Trace-Zero Abelian Varieties}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $k$ be algebraically closed of characteristic zero and let $K$ have degree at most $d$ over a purely transcendental extension of $k$ of arbitrary finite transcendence degree. Let $A/K$ be a polarized abelian variety of dimension $g$ with zero $K/k$-trace. For every closed subvariety $X$ of $A_{\overline K}$ of degree at most $D$, we cover the intersection of $X$ with the division hull of $A(K)$ by at most $M(g,D,d)$ cosets contained in $X$. The bound is independent of the Mordell--Weil rank and the field of definition of $X$. For nonzero trace, only the rank obtained by evaluating the constant quotient enters the exponent. For rational points we give a separate computable bound. In particular, the number of rational points on a nonconstant curve of genus at least two is bounded by a computable function of its genus and $d$. The proof uses marked fibered powers and differences of points on cycles of fixed degree.
\end{abstract}

\section{Introduction}

Let $k$ be an algebraically closed field of characteristic zero. We consider finitely
generated extensions $K/k$ admitting a transcendence basis $t_1,\ldots,t_b$ with
\begin{equation}\label{eq:field}
              [K:k(t_1,\ldots,t_b)]\le d.
\end{equation}
There is no bound on $b$. Let $A/K$ be an abelian variety of dimension at most $g$ with an
ample line bundle $L$ over $K$. The degree of a closed subvariety is the sum of the
$L$-degrees of its reduced geometric components, taken in their respective dimensions. A
coset is a translate of an abelian subvariety, including the case of a point. Put
\[
 A(K)^{\divh}=\{x\in A(\Kb):[n]x\in A(K)\text{ for some } n\ge1\}.
\]

\begin{theorem}[Trace zero]\label{thm:zero}
If $\Tr_{K/k}(A)=0$, then for every closed $X\subset A_{\Kb}$ of degree at most $D$ there are
at most $M(g,D,d)$ cosets $Z_i\subset X$ such that
\begin{equation}\label{eq:divcover}
       X(\Kb)\cap A(K)^{\divh}
          =\bigcup_i\big(Z_i(\Kb)\cap A(K)^{\divh}\big).
\end{equation}
The same cosets work simultaneously for every subgroup of $A(K)^{\divh}$.
\end{theorem}

In particular, if $X$ contains no positive-dimensional coset, the bound counts individual
points. Equation~\eqref{eq:divcover} allows division by unbounded integers and imposes no
bound on the degree of a field of definition for $X$.

\subsection{The rank of the constant part}

For a finite-rank subgroup $\Gamma$ of the points of an abelian variety over an algebraically
closed field of characteristic zero, the uniform Mordell--Lang theorem of Gao, Ge and K\"uhne
\cite[Theorem~1.1]{GGK} gives a coset bound of the form $c(g,D)^{1+\rk\Gamma}$. Our result
for function fields replaces the exponent by one that measures only a group of constant points.

Let $\chi:A\to C_K$ be the $K/k$-image, the universal homomorphism to a constant abelian
variety. Fix a smooth integral projective model $B_0/k$ of $K$ and a point $b_0\in B_0(k)$.
Every $K$-point of $C_K$ extends uniquely to a morphism $B_0\to C$. Thus evaluation defines a
homomorphism $\operatorname{ev}_{b_0}:C(K)\to C(k)$. For $\Gamma\subset A(K)^{\divh}$ put
\begin{equation}\label{eq:rank}
     r=\rk_{\Z}\operatorname{ev}_{b_0}\big(\chi(\Gamma\cap A(K))\big),
        \qquad \rk_{\Z} H=\dim_{\Q}(H\otimes_{\Z}\Q).
\end{equation}

\begin{theorem}[Rank on the constant quotient]\label{thm:rank}
For the data of \eqref{eq:field} and \eqref{eq:rank}, let $r$ be finite. For any closed
subvariety $X\subset A_{\Kb}$ of degree at most $D$, the intersection $X(\Kb)\cap\Gamma$ is
covered by at most
\[
                           M(g,D,d)^{1+r}
\]
cosets of abelian subvarieties contained in $X$. The constant is independent of $b_0$ and of
the model $B_0$.
\end{theorem}

The composite of the trace map with $\chi$ is induced by an isogeny of abelian varieties over
$k$ \cite[Theorem~6.9]{Conrad}. When the trace vanishes, $C=0$. Theorem~\ref{thm:zero}
follows from Theorem~\ref{thm:rank} with $\Gamma=A(K)^{\divh}$, followed by intersection with
any subgroup.

For example, on a constant abelian variety take the group of maps from $B_0$ sending $b_0$ to
the origin and take its division hull. Every rational member evaluates to torsion, so $r=0$.
At the opposite extreme, let a smooth constant curve of genus at least two be embedded in its
Jacobian and let $\Gamma$ be generated by arbitrarily many distinct constant points on it.
The curve contains no positive-dimensional coset. Thus some dependence on the constant points
is necessary.

\subsection{The computable bound}

The rational-point assertion uses a different part of the argument. It also describes what
replaces cosets when the trace is nonzero.

\begin{theorem}[Rational uniformity]\label{thm:rational}
There is a computable integer $M_0(g,D,d)$ with the following properties.
\begin{enumerate}
\item If $\Tr_{K/k}(A)=0$ and $X\subset A_{\Kb}$ has degree at most $D$, then $X(\Kb)\cap
A(K)$ is covered by at most $M_0(g,D,d)$ cosets contained in $X$. This holds simultaneously
for all subgroups of $A(K)$.
\item For any trace and every closed $K$-subvariety $X\subset A$ of degree at most $D$, the
set $X(K)$ is a union of at most $M_0(g,D,d)$ sets of the form
\begin{equation}\label{eq:pieces}
                    a_i+B_i(K)+f_i(T_i(k)).
\end{equation}
Here $a_i\in A(K)$, $B_i\subset A$ is an abelian subvariety over $K$, $T_i$ is smooth,
integral and projective over $k$, and $f_i:(T_i)_K\to A$ sends a chosen $k$-point to zero.
The entire geometric sum $a_i+B_i+f_i((T_i)_{\Kb})$ lies in $X_{\Kb}$.
\end{enumerate}
\end{theorem}

The algorithm takes the integers $g,D,d$ as input and returns an upper bound on the number of
pieces. It requires neither a list of generators of $A(K)$ nor an algorithm for finding the
pieces of an individual intersection. We make no effectivity assertion for $M$ in
Theorems~\ref{thm:zero} and~\ref{thm:rank}.

\begin{theorem}[Uniformity for curves]\label{thm:cap}
For each $g\ge2$ and $d\ge1$ there is a computable $N(g,d)$ such that every smooth projective
geometrically integral curve $C/K$ of genus $g$ satisfies
\begin{enumerate}
\item $\#C(K)\le N(g,d)$ if $C$ is not $K$-isomorphic to a constant curve,
\item $\#(C(K)\setminus C_0(k))\le N(g,d)$ if $C=(C_0)_K$.
\end{enumerate}
\end{theorem}

This gives the uniformity conjecture formulated by Caporaso \cite[pp.~2--3]{Cap} for complex
function fields. For a base curve $B$ one may take $d=\gon(B)$, irrespective of its genus.
The first assertion also applies to a nontrivial twist of a constant curve. Compare the
conditional result of Abramovich and Voloch for hyperelliptic bases and their discussion of
fixed gonality \cite[Theorem~1.8 and Corollary~3.7]{AV}. Yu \cite[Theorem~1.3]{Yu} gives an
explicit bound for curves over function fields in terms of the rank. Here the field degree in
\eqref{eq:field} replaces the need for a rank bound in the rational-point count.

\subsection{The proof in outline}

First we work over a purely transcendental field. On a high fibered power we send a frame of
marked points to the standard projective frame of a pluricanonical image. Abramovich's
pointed fibered-power theorem \cite{Abr} makes the space of these records of general type. On
a computable dense open every rational record is constant. A single choice of frame then
accounts for all marks of all tuples in that open, even for a twisted fiber. The remaining
points lie in a proper cut of bounded degree. Restriction of scalars treats \eqref{eq:field}.

The second step concerns division points on a subvariety defined over an extension of
unbounded degree. We replace the subvariety by the incidence of points on \emph{all} cycles
of its dimension and exact degree, and take differences of the marked points. This gives a
variety defined over a controlled field. The key geometric assertion is that a general tuple
on the original variety escapes the positive-dimensional cosets in this new variety, also
after a fixed multiplication map. We then bound Galois orbits using uniform Manin--Mumford
and return to rational points with one multiplier. Galois averaging bounds the contribution
of constant families by \eqref{eq:rank} over the original field.

The proof of Theorem~\ref{thm:rational} and its curve consequence is independent of the
finite-rank theorem \cite{GGK} and the torsion bounds \cite{LY,GG}. The division-hull
argument uses both inputs. Section~\ref{sec:orbits} obtains the common multiplier,
and Section~\ref{sec:finish} completes the proof using the two incidence conditions.
The geometric estimate for the rational-point argument is proved
in the appendix using the Witt-vector method of \cite{Vojta,abc}. We give the numerical
choices and an algorithm that treats all possible cuts together. No arithmetic height
inequality over number fields is used.

\section{Bounded families and abelian subvarieties}\label{sec:bounded}

\subsection{Conventions on effectivity}

A bounded family here is a finite list of projective families over parameter schemes of
finite type over $\Qb$, with fixed relative projective embeddings after stratification. For
abelian varieties we include the group law, inverse and identity. A member over a field
containing $\Qb$ comes with its parameter over that field. We call the list effective when it
is given by finite algebraic data on which the operations below can be performed. The
algorithms run on these data over the algebraic numbers. In particular the entries of a
particular point in an arbitrary field $k$ never serve as inputs to a computation.

We recall how we use the standard effective operations of algebraic geometry. Elimination,
primary decomposition, Hilbert polynomial calculations and computations with coherent sheaves
reduce to polynomial and module calculations. We stratify a parameter space so that fibers of
images, components, and the required incidence relations have the specified properties. On a
geometric generic fiber these operations use finite extensions of finitely generated fields
over $\Qb$. To implement a shrinking, enumerate smaller nonempty affine opens and verify the
finite conditions there. The tests for membership, containment and coverage can be expressed
by elimination over algebraically closed fields. For fiber dimensions, geometric integrality
and Hilbert polynomials one can use generic flatness and factorization followed by
stratification. Equivalently one uses comprehensive Gr\"obner calculations on the parameter
space. The complementary proper closed subsets are treated by Noetherian induction.

We use resolution in characteristic zero. A smooth projective birational model of a
projective generic fiber can also be obtained by searching for a smooth projective variety
and a birational morphism, with inverse on specified dense opens. Existence makes this a
terminating search. For a quotient by a given abelian subvariety, search over the generic
field for a smooth geometrically integral projective group and a surjective homomorphism
having that geometric kernel. The kernel is determined by its points in characteristic zero.
The quotient theorem for abelian varieties gives existence, and the resulting data spread
after shrinking. These searches use witnesses of the required properties. In particular, they
do not call a decision procedure for general type.

\subsection{Controlling a polarization of arbitrary type}

The ambient degree $\deg_L A$ need not be bounded. We give the reduction that permits the use
of bounded families without this extra parameter.

\begin{lem}\label{lem:generated}
Let $X$ be geometrically integral of dimension $s>0$ with $0\in X\subset A$. The abelian
subvariety $G$ generated by $X$, together with $X$ and its embedding by the complete system
of $3L|_G$, belongs to an effective bounded family depending only on $g,D$.
\end{lem}
\begin{proof}
Use additive notation for line bundles and put $H=3L$. This is very ample and $\deg_H X\le
3^gD$. Let $m=2g$ and write $\mu:X^m\to A$ for the sum of $g$ pairwise differences. Its image
is $G$. Indeed the successive sums of $X-X$ are nested irreducible closed sets, and equality
of consecutive dimensions forces stability under adding $X-X$. Once stable, the image is a
connected subgroup. If the dimension increases at every step it reaches $\dim A$ by step $g$.

Write $h=\dim G$, let $P$ be the sum of the $m$ pullbacks of $H$, and let $\epsilon_i$ be the
signs in $\mu$. In numerical classes on $A^m$ we have
\[
    mP-\mu^*H\equiv
         \sum_{i<j}(\epsilon_i\operatorname{pr}_i-
                           \epsilon_j\operatorname{pr}_j)^*H .
\]
This is the quadratic identity for the Riemann form of a polarization, and holds over any
algebraically closed field of characteristic zero by descent of the data to a finitely
generated field and comparison over $\C$. The right side is nef. On $X^m$ it follows that
\begin{equation}\label{eq:generated}
 \deg_H G \le (\mu^*H)^h P^{ms-h}
      \le m^h P^{ms}
      =m^h\frac{(ms)!}{(s!)^m}(\deg_H X)^m .
\end{equation}
For the first inequality, the degree after cutting the generic fiber by $ms-h$ hyperplanes of
$P$ is a positive integer. The last equality follows by expanding on the product.

The complete embedding of $G$ is nondegenerate, so its ambient dimension is at most
$\deg_H G+h-1$, bounded by \eqref{eq:generated}. The graphs of addition and inversion have bounded degree in the indicated product
embeddings, by the same inequality with two entries and numerical invariance of $H$ under
inversion. The varieties and the graphs can therefore be parameterized in finite type. For
set-theoretic equations, forms through the degree bound suffice, by linear projection
separating an exterior point from a projective variety. After passing to reduced structures
on strata, impose the graph, group, smoothness and containment conditions. This proves the
assertion.
\end{proof}

Translation of $X$ by a point of the intersection puts the origin on it and preserves
numerical degrees. In Lemma~\ref{lem:generated} the embedding of $G$ is defined over the
field of $G$ and $L$, even if the translated $X$ is only geometric. We choose a basis of the
complete linear system over that field.

\subsection{Components, stabilizers and proper cuts}

For a closed subvariety $Z$ of an abelian variety, write
\[
     E(Z)=\bigcup_{\substack{a+B\subset Z\\\dim B>0}}(a+B)
\]
over the algebraic closure. We use $E(Z)$ as a set until Section~\ref{sec:incidence}, where
we give its closed construction. A point outside $E(Z)$ stays outside the corresponding union
for any closed subvariety containing it.

For any field $F$ of characteristic zero, an $F$-point on a reduced $F$-variety lies either on a unique geometric component or
on a pairwise intersection. In the former case the component is defined over $F$. The union
of the pairwise intersections is defined over $F$, has smaller maximum dimension and bounded
total degree by B\'ezout. This reduction works even before bounding the ambient projective
dimension. In a family label geometric components by taking a finite Galois extension
defining the generic components and descending each to its stabilizer field. Spread the
component families over the resulting finite covers, which are \'etale after shrinking.
Geometric integrality, distinctness, maximality and set-theoretic coverage hold on a common
open. Pairwise intersections are a closed construction using the finite cover of distinct
ordered labels. The complement in the parameter space is handled by induction.

The stabilizer $\Stab(Z)$ is defined by $z+Z=Z$. This condition and the identity component
can be computed in families by the same operations. We recall the general-type criterion for
the case of a finite stabilizer.

\begin{lem}\label{lem:ueno}
A positive-dimensional integral subvariety of an abelian variety with finite translation
stabilizer is of general type.
\end{lem}
\begin{proof}
We may work over $\C$ by finite presentation. Wedges of invariant differentials on a
resolution give the Pl\"ucker coordinates of the tangent Gauss map. If this map has
positive-dimensional general fibers, the differences of points of an irreducible
positive-dimensional component of such a fiber generate a positive-dimensional abelian
subvariety with tangent space in the common translated tangent plane. Indeed, take the
closure of the component and differentiate a dominant sum of differences from a finite
product of that closure at general smooth points.

Only countably many abelian subvarieties occur in a fixed complex abelian variety, by
integral homology. For each one the condition that its tangent space be contained in the
translated tangent plane is closed on the smooth locus. Since an irreducible complex variety
cannot be covered by countably many proper closed subsets, a fixed positive-dimensional
subgroup is tangent along a dense open. Its invariant vector fields preserve the ideal of the
variety, contradicting the finite stabilizer. The Gauss map is therefore generically finite
onto its image. Its Pl\"ucker system is a subsystem of the canonical system of the
resolution, which proves bigness.
\end{proof}

\begin{lem}[Cutting a set of marks]\label{lem:cut}
Let $Z$ be geometrically integral and projective over an infinite field $F$, and $O\subset
Z^n$ a dense open over $F$. Suppose its complement is cut out on $Z^n$ by multihomogeneous
equations of multidegrees at most $D'$ in each variable. If $R\subset Z(F)$ is nonempty and
$R^n\cap O=\varnothing$, then $R$ lies in a proper hypersurface section of $Z$ of degree at
most $D'$.
\end{lem}
\begin{proof}
Choose one equation nonzero on $Z^n$. It vanishes on $R^n$. In degree $j$ let $V_j$ be the
space of ambient forms modulo those vanishing on $Z$. If $R$ is contained in no such cut, its
evaluations span $V_j^\vee$ for each degree used in the equation. Choose homogeneous
representatives of the points to define the evaluations. The product evaluations then span
the dual of the tensor product of the $n$ spaces. This contradicts the nonzero restriction of
the chosen equation. Since $R$ is nonempty the cut can be taken of positive degree.
\end{proof}

\section{Marked fibered powers over a rational field}\label{sec:frames}

We first take $F=k(t_1,\ldots,t_b)$. The geometric argument needs an effective form of the
following fact. Its proof is given in the appendix, including the passage from a family of
hypersurface sections of bounded degree to a computed open.

\begin{prop}[Effective curve bound]\label{prop:open}
Given an integral projective variety $Y$ of general type over $\Qb$, with hyperplane class
$H$, one can compute a dense open $U_Y$ and a rational number $c>0$ such that
\begin{equation}\label{eq:curve}
                       \deg f^*H\le c(2g(C)-2)
\end{equation}
for every nonconstant morphism from a smooth integral projective curve $C$ to $Y$ whose image
meets $U_Y$. The same choices work over every algebraically closed extension.
\end{prop}

In particular, every $F$-point of $U_Y$ belongs to $U_Y(k)$. Such a point is the generic
value of a rational map $\A_k^b\dashrightarrow Y_k$. If this map were nonconstant, take two
$k$-points in the inverse image of the open with different images and restrict to their line.
Properness would give a nonconstant map from $\PP^1$ meeting $U_Y$, contrary to
\eqref{eq:curve}. For $b=0$ the assertion is immediate.

\subsection{A model fixed by an ordered frame}

\begin{prop}\label{prop:frame}
Let $\mathcal Z\to S$ be an effective projective family over $\Qb$ on an integral base, with
positive-dimensional geometrically integral generic fiber of general type. After shrinking
$S$ to an effective dense open, one can compute an integer $n$ and a fiberwise dense open
$O\subset\mathcal Z^n_S$ with the following property.

For $s\in S(F)$ put $Z=\mathcal Z_s$. If $O_s(F)$ is nonempty, there are a projective
integral $k$-variety $T$ and a birational $F$-map $\psi:T_F\dashrightarrow Z$ such that every
coordinate of every tuple in $O_s(F)$ is the image of a $k$-point at which $\psi$ is regular.
\end{prop}
\begin{proof}
Resolve the generic fiber and spread the resolution to a smooth projective family with
geometrically integral fibers. There is an isomorphism of fiberwise dense opens with the
original family. Choose $l>0$ such that the complete $l$-canonical map of the resolved
generic fiber is birational onto its image. This can be found by testing successive positive
integers. After shrinking, its space of sections forms a free bundle of rank $a+1$ commuting
with base change. The map
\[
                   \phi_s:\mathcal Z_s\dashrightarrow Z_s'\subset\PP^a
\]
is an isomorphism on the indicated opens after a further restriction, and the nondegenerate
images have a fixed Hilbert polynomial. These conditions are obtained by spreading the graph,
the generic image closure and the inverse on dense opens.

Take $n\ge a+2$ ordered marks $P=(P_1,\ldots,P_n)$ in the isomorphism open and require the
first $a+2$ images to be a projective frame. This is a dense open condition, since the image
is integral and nondegenerate. Let $h_P$ be the unique projectivity taking the frame to the
standard ordered frame. Matrix inversion and diagonal rescaling show that it varies regularly
with the frame. Record
\begin{equation}\label{eq:record}
       \Theta_n(P)=\big(h_P Z_s',h_P\phi_s(P_1),\ldots,h_P\phi_s(P_n)\big)
\end{equation}
in the Hilbert scheme times $(\PP^a)^n$. Write $W_n$ for the reduced projective closure of its image.

\paragraph{General type of the record.}
For all sufficiently large $n$, $W_n$ has positive dimension and is of general type. Here we
need the pointed conclusion of Abramovich's Theorems~0.1 and~3.1 \cite{Abr}. On a common
dense open of the fibered power, equality of pointed birational moduli is equivalent to a
birational identification of the two fibers, invertible at the marks and carrying one ordered
tuple to the other. Such an identification acts projectively on the complete pluricanonical
images. The first $a+2$ marks fix the projectivity, giving equality in \eqref{eq:record}.
Conversely equality of these records supplies a projectivity identifying the images and all
marks, hence a birational identification regular and invertible there.

Thus the two maps have the same fibers on that open. The joint image closure projects
birationally to both targets. Indeed a dense open of the closure lies in the actual joint
image and the projections are injective there on geometric points, giving generic degree one
in characteristic zero. The complex form of the pointed theorem suffices, since these
families are over $\Qb$. Bigness of the canonical bundle on a smooth model can be tested by
the existence of a pluricanonical map with full-dimensional image. Run these tests for the
pairs $(n,l')$ in increasing order of $n+l'$, using the $l'$-canonical map on a resolution of
$W_n$. Some test succeeds. Thus the construction requires no advance bound on a fibered power
in Abramovich's theorem.

\paragraph{All tuples in the same fiber.}
Apply Proposition~\ref{prop:open} to the resulting $W_n$. Take $O$ to be the open where the
construction is defined and $\Theta_n$ lands in $U_{W_n}$. Shrink $S$ to ensure that $O$ is
dense on every geometric fiber. For $P\in O_s(F)$ its record is constant. Thus $h_P Z_s'=T_F$
for a projective integral $k$-variety $T$ and all normalized marks belong to $T(k)$.

If $Q\in O_s(F)$ is another tuple, $h_P h_Q^{-1}$ identifies the two constant images. The
scheme of such projectivities is defined over $k$ and is zero-dimensional. Indeed, if
nonempty it is a translate of a projective stabilizer, which acts faithfully on a
nondegenerate variety containing a frame and lies in the finite birational automorphism group
of a variety of general type. One can also see the dimension assertion by observing that a
positive-dimensional connected linear stabilizer would contain a one-parameter additive or
multiplicative subgroup acting nontrivially. Its orbits would give rational curves meeting
the open of Proposition~\ref{prop:open}. Thus $h_P h_Q^{-1}$ is defined over $k$, since $k$
is algebraically closed. The single map
\[
                           \psi=\phi_s^{-1}h_P^{-1}
\]
now accounts for every mark of $Q$ by a point of $T(k)$. This works over $F$ itself,
including when the original family has twists.
\end{proof}

\subsection{Maps from constant varieties}

We recall two elementary consequences of the trace and Albanese constructions. For the trace,
the image, their base change under extensions of constants and their relation, we use
\cite[Theorems~6.4, 6.8, 6.9 and 6.12]{Conrad}. For a regular extension in characteristic
zero the trace map is a closed immersion, since its finite kernel is connected. Write $A_{\rm
c}$ for its image when the extension is understood.

If $T$ is smooth integral projective over $k$, every rational map $T_K\dashrightarrow A$
extends to a morphism by Weil extension. Indeed one can resolve by smooth blowups. The last
exceptional fibers are projective spaces, which every morphism to an abelian variety
contracts. The reduced graph then projects finitely and birationally to the preceding smooth
model, so the map descends. Iteration proves the assertion. If $T$ is singular, resolve it
over $k$ first. Every $k$-point of $T$ lifts to a $k$-point of the resolution by proper
surjectivity and algebraic closedness. A value where the original map is defined is unchanged
by this lift.

For a morphism $f:T_K\to A$ with $T$ smooth, choose $t_0\in T(k)$. Then $f-f(t_0)$ factors
through $\Alb(T)_K$ by a homomorphism and this homomorphism factors through the $K/k$-trace.
In particular differences of its values on $T(k)$ lie in the image of the constant points of
the trace, and $f$ is constant if the trace vanishes.

\section{Uniform decompositions of rational points}\label{sec:rational}

For the later argument with division points we retain control of the degrees of the constant
images away from the coset locus. The proof of the full decomposition has a separate lifting
step for which no such degree estimate is needed.

\begin{prop}\label{prop:families}
Fix an effective bounded family of abelian varieties $B$ with closed subvarieties $Z$, and
$d\ge1$. There are computable bounds depending only on the family and $d$ with the following
properties for every member over a field $K$ satisfying \eqref{eq:field}.
\begin{enumerate}
\item The points of $Z(K)$ outside $E(Z)$ are covered by a bounded number of images of $T(k)$
under morphisms $T_K\to Z$, with $T$ smooth integral projective over $k$. Their closed
geometric images belong to bounded families and in particular have bounded degree.
\item The entire set $Z(K)$ is a union of a bounded number of sets of the form
\eqref{eq:pieces}, with the geometric containment there.
\end{enumerate}
\end{prop}

\begin{proof}
We first prove both assertions over $F=k(t_1,\ldots,t_b)$. Induct on the maximum dimension of
a fiber and within that induction on closed subsets of the parameter space. In dimension zero
one can count points by degree. Partition into integral parameter spaces and use the
component construction of Section~\ref{sec:bounded}. Outside the pairwise intersections, a
unique component label of a rational point is rational, so one can work over the labeling
parameter itself. The number of possible labels in a fiber is bounded. The family of pairwise
intersections has smaller maximum dimension. All these steps involve only finite
stratifications and sums of bounds. We can thus treat a geometrically integral family over a
smooth integral base, shrinking whenever necessary and using induction on the complement.

\paragraph{Finite stabilizer.}
Suppose first that the translation stabilizer is finite on the stratum under consideration.
The generic fiber is of general type by Lemma~\ref{lem:ueno}. Use
Proposition~\ref{prop:frame}. In each fiber with a tuple in $O(F)$ the inverse normalization,
after resolving the constant source, gives a morphism to $B$ accounting for all the marks on
all such tuples. Its image lies in $Z$ by closedness and equals $Z$ by dominance. It
contributes a single term to \eqref{eq:pieces} with zero abelian subgroup, after subtraction
of one constant value into the translating point.

Let $R$ consist of the points left over, using all of $Z(F)$ if there was no tuple in the
open. Then $R^n\cap O=\varnothing$. The complement of $O$ on the relative fibered power is
defined by equations of bounded multidegree over the field of each parameter. If $R$ is
nonempty, Lemma~\ref{lem:cut} puts it in a proper cut of bounded degree defined over $F$.
Parameterize \emph{all} such cuts by their forms, omitting those vanishing identically on a
fiber. Their maximum dimension drops, so induction treats $R$. Every term produced by
induction is contained geometrically in $Z$, including terms that also cover points removed
earlier. This proves equality of sets in the second assertion.

For the first assertion the points outside $E(Z)$ are still outside the corresponding union
on every component and cut used to cover them. The image of each morphism constructed for
this assertion is a member of one of the finitely many families of components, intersections
and cuts reached by the induction. This proves the degree assertion without bounding the
equations of the morphisms from their resolved sources.

\paragraph{Positive-dimensional stabilizer.}
Let $q:B\to Q$ be the quotient by the connected stabilizer of $Z$. The first assertion is
empty, since every point is on a translate of the kernel. For the second assertion $W=q(Z)$
is of smaller dimension and $Z=q^{-1}(W)$. After stratification the quotient and $W$ lie in
effective families as in Section~\ref{sec:bounded}. Apply induction to $W$.

Consider one term $w+J(F)+f(T(k))$ of the decomposition downstairs. Discard it if it misses
$q(B(F))$. Otherwise choose $x\in B(F)$ with
\[
                  q(x)=w+j_0+f(t_0),\qquad j_0\in J(F),\ t_0\in T(k).
\]
Factor $f(t)-f(t_0)=\psi(\alpha(t))$ through the Albanese map $\alpha:T\to P$ based at $t_0$.
Poincar\'e reducibility gives a homomorphism $v:Q\to B$ over $F$ with $qv=[m]$ for some
$m>0$. Let $T'$ be the connected component containing $(t_0,0)$ of the pullback of $[m]:P\to
P$ along $\alpha$. It is smooth projective and integral, and $T'\to T$ is finite \'etale and
surjective. In particular every $k$-point lifts. The morphism
\[
                f':T'_F\longrightarrow B,\qquad (t,u)\longmapsto v\psi(u)
\]
satisfies $qf'(t,u)=f(t)-f(t_0)$. Hence
\[
                        x+(q^{-1}J)(F)+f'(T'(k))
\]
accounts for every rational point above the chosen term. Conversely its geometric sum lies in
$Z$, since its image lies in $W$. The group $q^{-1}J$ is connected because $q$ has connected
kernel. Each term costs just one term upstairs, independently of $m$. This completes both
inductions over $F$.

\paragraph{Finite extensions.}
For $K/F$ of degree at most $d$, apply the two assertions over $F$ to
$\Res_{K/F}Z\subset\Res_{K/F}B$. These pairs belong to effective bounded families. To see
this, use universal monic separable polynomials of each degree through $d$, restrict
parameters and group laws along the corresponding finite \'etale algebras, and pass to the
finite cover ordering the roots. There the constructions are products of conjugate families.
The Segre embedding descends via the permutations of the tensor factors, after trivializing
the descended vector bundle on strata. Projectivity and all resulting degree bounds are thus
uniform. Every $K/F$ in question occurs by the primitive element theorem.

Over $K$ project to the factor for the distinguished embedding of $K$. For the second
assertion the image of each geometric sum is contained in $Z$. Replace the projection of the
subgroup of rational points by all $K$-points of its connected image in $B$. This still lies
in $Z(K)$ after adding the translating point and the constant image, and the restricted
tuples for all original points were covered before the enlargement.

For the first assertion, a positive-dimensional coset through a restricted tuple has
positive-dimensional projection to some conjugate factor. Conjugating back gives a
positive-dimensional coset through the original point in $Z$. Thus a point outside $E(Z)$
gives a tuple outside the coset locus of the restriction of scalars. The projected constant
images remain of bounded degree, by taking the proper images of their bounded closed families
on the cover ordering the factors. This proves both assertions.
\end{proof}

\subsection{From geometric subvarieties to rational points}

\begin{proof}[Proof of Theorem~\ref{thm:rational}]
First take a closed $K$-subvariety. For each geometrically integral component defined over
$K$ with a rational point, translate such a point to zero, use Lemma~\ref{lem:generated} and
apply Proposition~\ref{prop:families}(2). Translate back. Points in intersections of distinct
geometric components are treated recursively on the closed union of these intersections as in
Section~\ref{sec:bounded}. The total number of components is bounded at every step by the
total degree, with the new degrees bounded by B\'ezout in the embedding by $3L$. All
dimensions decrease in the intersection steps. This gives the asserted computable bound for
\eqref{eq:pieces}.

For a geometric $X$ the rational points under consideration are exactly the $K$-points of the
reduced intersection of all its Galois conjugates. This intersection is defined over $K$ and
has bounded degree independent of the number of conjugates. Indeed, start with each component
of $X$. If it is contained in the full intersection, keep it. Otherwise choose a single
conjugate not containing it and replace it by the components of that intersection. Each step
decreases dimension, and B\'ezout bounds the total degrees at each step. For example,
starting with total degree $D'=3^gD$ in the $3L$ embedding, a bound $(1+D')^{g+2}$ suffices
for the total degree of the retained components. Here one can use the projective B\'ezout
inequality for the sum of the degrees of the components of an arbitrary intersection.

Apply the result for $K$-subvarieties to the descended intersection. If $\Tr_{K/k}(A)=0$, the
normalized $f_i$ of \eqref{eq:pieces} vanish by the Albanese argument. The remaining terms
are precisely the rational points of cosets contained in $X$. Intersecting with an arbitrary
subgroup gives the simultaneous assertion. The larger of the two computed bounds is a valid
$M_0$.
\end{proof}

\subsection{Computing a bound from the input integers}

We describe how to count without choosing rational points. Beginning with $g,D,d$,
use \eqref{eq:generated} on the possible dimensions and degree bounds, including those from
the descent by intersections, and form the resulting finite lists of embedded families.
Make the restrictions of scalars of degrees $1,\ldots,d$ before recursing over the rational
field. Assign a nonnegative integer to each family in the proof of
Proposition~\ref{prop:families} by the following rules.
\begin{enumerate}
\item For dimension zero take the maximum geometric length on the flat strata. For
alternative parameter strata use the maximum of their bounds.
\item For component labels take the degree of the labeling cover times the largest bound
for a single labeled fiber, and add the bound for the family of pairwise intersections.
Compute the bounds for the labeled families directly on their geometrically integral
strata.
\item On the positive-stabilizer stratum use the bound of the quotient family. On a
finite-stabilizer stratum use one plus the maximum of the bounds for the families of
proper cuts in the finitely many degrees supplied by Lemma~\ref{lem:cut}. If there
are no such cuts use one.
\end{enumerate}
These rules count a full decomposition even if some of the possible terms are empty.
The same sums and maxima apply to the initial reduction to generated subgroups.
The recursion is finite by the two inductions in the proof. In particular one never
has to decide whether a given fiber has a rational point in the open of marked tuples.
The computation gives a recursive bound, with no claim about its practical size.

\subsection{Curves and twists}

\begin{proof}[Proof of Theorem~\ref{thm:cap}]
If $C(K)$ is empty there is nothing to prove. Choose a $K$-point and embed $C$ in its
Jacobian by the corresponding Abel map. The point supplies a theta divisor over $K$, and the
Abel curve has degree $g$ for the principal polarization by the Poincar\'e formula
\cite[p.~2]{Izadi}. No positive-dimensional coset lies in this curve, since that would make
it a genus-one curve. Every term of \eqref{eq:pieces} is therefore a single point or a
translated image of the constant points of a smooth projective variety.

If such an image map to $C$ is nonconstant, restrict it to a smooth connected complete
intersection curve $D$ in the source defined over $k$, still with dominant composite. Indeed
the required general projections and hyperplane sections form a nonempty open after extension
to $K$, and $k$-points of a parameter projective space are dense over $K$. One may test
nonconstancy by positivity of the degree of the pulled-back ample bundle on a general
complete intersection. This gives a dominant map $D_K\to C$.

For clarity, a dominant map from this constant curve makes $C$ constant over $K$, including
in the presence of twists. Use the complete tricanonical embedding of $C$ and choose fixed
$k$-points of $D$ whose images form a projective frame, possible by density. Normalize by
that frame over $K$. Over $\Kb$ there are only finitely many maps from $D_{\Kb}$ to smooth
curves of genus $g$ up to isomorphism of the target, by the de Franchis--Severi theorem, or
\cite[Corollary~1.4]{HM}. For the fixed marks each equivalence class gives at most one
normalized image and graph, by functoriality of the complete system. Consequently the Hilbert
points of the normalized image and graph have finite orbits under $\Aut(\Kb/k)$. Their
coordinates are in $k$. Indeed a transcendental coordinate ratio can be included in a
transcendence basis and translated by every integer, while a ratio algebraic over $k$ belongs
to $k$. The normalized model is already defined over $k$, and the normalization projectivity
was over $K$.

For a specified constant curve $C=(C_0)_K$, choose the Abel base point in $C_0(k)$. In any
nonconstant term, the pointed map to the constant Jacobian descends to $k$ by rigidity of
homomorphisms between constant abelian varieties. Its image is therefore constant. The outer
translation carries this image onto the fixed Abel curve. The scheme of such translations is
defined over $k$ and is zero-dimensional since the curve has finite stabilizer. Hence the
translation also belongs to $k$. Only point terms can contribute outside $C_0(k)$. In both
cases one can take $N(g,d)=M_0(g,g,d)$.
\end{proof}

\section{The contribution of the constants}\label{sec:constants}

We now work with $\Gamma$ as in Theorem~\ref{thm:rank} and with the fixed choice in
\eqref{eq:rank}. The group $\Gamma$ need not be Galois stable. We will use its images in
subquotients of $A$ and a bounded extension
\[
        K_*=K(A[3]),\qquad [K_*:K]\le |\GL_{2g}(\F_3)|.
\]
It is important to keep the rank on the original field $K$.

\begin{lem}\label{lem:kstar}
All geometric abelian subvarieties of $A$ and all homomorphisms from constant abelian
varieties to $A_{\Kb}$ are defined over $K_*$. The same assertions hold for a subquotient
$B=A_1/H$ with $H\subset A_1\subset A_{\Kb}$ abelian subvarieties. The quotient of $B$ by its
$K_*/k$-trace subvariety has zero trace over every finite extension of $K_*$.
\end{lem}
\begin{proof}
The geometric endomorphism group of $A$ is finite free as a $\Z$-module, and the Galois
action on it has finite image, since a finite basis is defined over a finite extension. Over
$K_*$ the action is trivial modulo three. In fact the difference of conjugate endomorphisms
kills $A[3]$ and hence factors through $[3]$. The same argument works for
$\Hom(C'_{\Kb},A_{\Kb})$ for every constant abelian variety $C'/k$, since all the
three-torsion of $C'$ is constant.

The kernel of reduction modulo three on an integral general linear group is torsion-free. For
$I+3^jM$ with $j\ge1$ and $M\not\equiv0\bmod 3$, powering by a prime different from three
preserves $j$, and cubing raises $j$ exactly by one. Thus all these maps descend to $K_*$. By
Poincar\'e reducibility every geometric abelian subvariety of $A$ is the image of an
endomorphism.

For a subgroup of $B$ take its connected inverse image in $A_1$. A homomorphism into $B$ from
a constant variety lifts after multiplication by a fixed positive integer to a homomorphism
into $A_1$, by reducibility. Descent of the multiple implies descent of the map because Hom
groups have no torsion. Consequently the $K_*/k$-trace accounts for all geometric maps from
constants. A nonzero homomorphism from a constant abelian variety to the quotient by the
trace would lift after multiplication to such a map into $B$ and would therefore project to
zero. The same argument applies to powers of $B$.
\end{proof}

For the rest of the proof put
\[
        \Lambda=\im\big(\Gamma\cap A_1(\Kb)\longrightarrow B(\Kb)\big).
\]
We allow replacement of $\Lambda$ by any subgroup of this image. Each member has a positive
multiple rational over $K_*$.

\begin{lem}[Rank after specialization]\label{lem:average}
For any $m\ge1$ and any embedding of abelian varieties $j:C'_{\Kb}\hookrightarrow B^m_{\Kb}$
with $C'$ over $k$, one has
\begin{equation}\label{eq:rankbound}
                       \rk_{\Z}(\Lambda^m\cap j(C'(k)))\le mr .
\end{equation}
\end{lem}
\begin{proof}
Choose $h:B^m_{\Kb}\to C'_{\Kb}$ with $hj=[l]$ for some $l>0$. Extend the composite on
$A_1^m$, after a further fixed multiple, to $u:A^m_{\Kb}\to C'_{\Kb}$ by reducibility. If
$j(c)\in\Lambda^m$ with $c\in C'(k)$, lift it to $\gamma\in(\Gamma\cap A_1(\Kb))^m$. We have
$u(\gamma)=[l']c$ with $l'>0$ fixed. Choose $q>0$ such that $[q]\gamma\in(\Gamma\cap A(K))^m$.

Take a fixed finite Galois extension $L'/K$ of degree $s$ defining $u$ and form
$v=\sum_{\sigma\in\Gal(L'/K)}{}^\sigma u$. Since $[q]\gamma$ and $c$ are fixed over $K$,
\[
               v([q]\gamma)=[sql']c .
\]
The homomorphism $v$ is defined over $K$, so it factors as $v=v_0\chi^m$ with $v_0:C^m\to C'$
over $k$. Evaluating at $b_0$ gives
\[
       [sql']c\in v_0\left(
          \operatorname{ev}_{b_0}\big(\chi(\Gamma\cap A(K))\big)^m\right).
\]
The group on the right is fixed and has rank at most $mr$. The integer $q$ may depend on $c$,
since tensoring with $\Q$ suffices for \eqref{eq:rankbound}. This also handles a constant
factor acquired only after extending the ground field.
\end{proof}

\begin{prop}\label{prop:count}
For $Y\subset B^m$ defined over $K_*$ in a fixed bounded family of polarized pairs there is a
constant $c_1$, depending only on $m,g,d$ and the family, such that
\begin{equation}\label{eq:count}
 \#\big((Y(K_*)\cap\Lambda^m)\setminus E(Y)\big)\le c_1^{\,1+r}.
\end{equation}
\end{prop}
\begin{proof}
Apply Proposition~\ref{prop:families}(1) over $K_*$ with field degree at most
$d|\GL_{2g}(\F_3)|$. This provides a bounded number of constant images of bounded degree. On
each image meeting the counted set choose a point $y_0$ in that set. Differences from $y_0$
of other counted points on the same image lie in $\Lambda^m$ and in the constant points of
the trace by the Albanese argument. Lemma~\ref{lem:average} bounds the rank of this
intersection by $mr$.

Apply \cite[Theorem~1.1]{GGK} to the translated image closure and this finite-rank group. Any
positive-dimensional coset in the resulting cover translates back to a coset in $Y$ and thus
contains none of the points counted in \eqref{eq:count}. Only point cosets contribute.
Translation preserves degree. The number of images is bounded independently of $r$, and
$1+mr\le m(1+r)$. Enlarging the constant proves the result. If $r=0$ this uses only the
rank-zero case of \cite{GGK}.
\end{proof}

\section{A common multiplier for bounded orbits}\label{sec:orbits}

\begin{lem}\label{lem:torsion}
Let $U/k$ have degree at most $d'$ over a purely transcendental extension of finite
transcendence degree. For every abelian variety of dimension at most $h$ over $U$ with zero
$U/k$-trace, the torsion in its group of $U$-points is killed by a single positive integer
$e(h,d')$.
\end{lem}
\begin{proof}
Only the following one-variable torsion theorem is needed. Over $F(t)$ with $F$ algebraically
closed of characteristic zero, torsion orders of rational points on a trace-zero abelian
variety of dimension at most $j$ are bounded in terms of $j$. Apply \cite[Theorem~1.1]{LY} or
\cite[Theorem~1.3]{GG} on the base $\PP^1_F$. Taking a common multiple of all orders up to
that bound and all dimensions through $j$ gives an annihilator $e_j$.

Restrict scalars from $U$ to the rational field. The dimension is at most $hd'$ and the trace
over $k$ is zero by adjunction. Write the rational field as $F(t)$ with $F$ purely
transcendental over $k$ in one fewer variable. Pass to the quotient by the $F(t)/F$-trace.
This quotient has zero relative trace by reducibility, also after the extension of constants
to $\overline F$ by \cite[Theorem~6.8]{Conrad}. If it has positive dimension, multiplication
by $e_{hd'}$ therefore sends the torsion into the trace subvariety. When the quotient is zero
no multiplication is needed.

The remaining torsion belongs to the $F$-points of the trace, since the trace map is
injective, torsion group schemes are finite \'etale and $F$ is algebraically closed in
$F(t)$. This abelian variety over $F$ has zero $F/k$-trace by the original trace hypothesis.
Repeat with one fewer variable. Each step charging a factor $e_{hd'}$ strictly decreases the
dimension of the remaining abelian variety. At the constant field a variety with zero trace
is zero, so $e(h,d')=e_{hd'}^{hd'}$ works, independently of the number of variables.
\end{proof}

\begin{prop}\label{prop:multiplier}
For $m,s\ge1$ there is an integer $N=N(g,d,m,s)>0$ with the following property. If
$z\in\Lambda^m$ has at most $s$ conjugates over $K_*$, then
\begin{equation}\label{eq:multiplier}
                              [N]z\in B^m(K_*).
\end{equation}
\end{prop}
\begin{proof}
The Galois closure $L'$ of the point field over $K_*$ has degree at most $s!$. Some multiple
of $z$ is rational over $K_*$, so every $\sigma z-z$ is torsion in $B^m(L')$. By
Lemma~\ref{lem:kstar} the quotient by the trace subvariety of $B^m$ still has zero trace over
$L'$. Apply Lemma~\ref{lem:torsion} with
\[
         h=gm,\qquad d'=s!\,d|\GL_{2g}(\F_3)|.
\]
Put $e=e(h,d')$. Each $[e](\sigma z-z)$ is torsion in the trace subvariety and therefore
rational over $K_*$ since $k$ is algebraically closed. The cocycle identity now makes
$\sigma\mapsto[e](\sigma z-z)$ a homomorphism from $\Gal(L'/K_*)$ into a group with trivial
Galois action. Its image is killed by $s!$. Thus $N=e\,s!$ works. Unlike the multiple used in
the rank calculation, this $N$ is uniform in the point.
\end{proof}

\section{Differences on cycles of exact degree}\label{sec:incidence}

For the passage from rational to division points we need a parameter construction that
forgets the field of definition of the given subvariety. The obstruction to counting
individual points is the locus $E(Z)$ of Section~\ref{sec:bounded}.

\begin{lem}\label{lem:exceptional}
For closed subvarieties in a projective family of abelian varieties in characteristic zero,
$E(Z)$ is cut out by a closed construction compatible, as a set, with every geometric fiber.
In a bounded family its complexity is bounded.
\end{lem}
\begin{proof}
Over the projective bundle of directions in the relative Lie algebra consider pairs $(x,[v])$
for which all iterated derivatives of the local ideal of $Z$ in the invariant direction $v$
vanish at $x$, including the derivatives of order zero. Locally normalize a coordinate of $v$
to one. Extend the invariant derivation $D_v$ vertically, keeping the direction coefficients
fixed. Start from the ideal $I$ and repeat
\[
                              I\longmapsto I+D_v I .
\]
The ascending chain stabilizes on each affine chart. By the product rule, at that stage all
further derivatives lie in the same ideal. Rescaling a direction does not change the test.
Thus the conditions glue and define a closed set whose projection to the abelian variety is
proper. Specializing the finitely many derivatives gives the same vanishing test on geometric
fibers, since the stabilized derivative inclusions specialize as well.

Over $\C$ the condition says that $x+\exp(tv)$ lies in $Z$ as a germ, and hence for every
$t\in\C$ by analytic continuation. The Zariski closure of the analytic subgroup $\exp(\C v)$
is a positive-dimensional abelian subvariety. Conversely a coset through $x$ supplies such a
direction. This argument also shows that nilpotents in a fiber presentation have no effect on
the test.

For a general algebraically closed field, descend the data of the fiber and point to a
finitely generated field over $\Q$ and embed that field into $\C$. A witnessing subgroup
there has a particular Hilbert polynomial. Its existence and containment of its translate in
$Z$ are constructible conditions on that Hilbert scheme, so a witness exists over the
algebraic closure of the field of definition as well. The converse follows by the same base
change or the derivative test. No bound on the degree of this witness is needed, since the
finite derivative calculation already defines the locus in the family.
\end{proof}

\subsection{The incidence variety}

Let $B$ have a fixed very ample embedding in a bounded family. Let $X\subset B_{\Kb}$ be
integral of dimension $a>0$, degree $e$ and finite translation stabilizer. Take the
projective Chow space $\mathcal P$ of effective cycles of pure dimension $a$ and degree
\emph{exactly} $e$ supported in $B$. We choose
\[
                       n\ge2,\qquad n>\dim\mathcal P
\]
using the dimension of the ambient Chow space as a uniform upper bound. Write
\begin{align*}
  \delta:B^n&\longrightarrow B^{n-1},\\
       (x_1,\ldots,x_n)&\longmapsto (x_2-x_1,\ldots,x_n-x_1).
\end{align*}
Let $I\subset B^n$ be the locus of tuples whose entries all belong to the support of one
cycle of $\mathcal P$. Put
\begin{equation}\label{eq:incidence}
               Y=\delta(I),\qquad Y_q=[q]Y\quad(q\ge1).
\end{equation}
The support incidence is projective, so $I$ and $Y$ are closed. They are defined over the
field of the embedded abelian variety. Their construction uses $a,e$ but no coefficients of
$X$. Translation on $B$ preserves dimension and degree, hence $I$ is invariant under diagonal
translation and
\begin{equation}\label{eq:preimage}
                             \delta^{-1}(Y)=I .
\end{equation}
All these loci are bounded in families for fixed $a,e,n,q$.

\begin{lem}[Difference lemma]\label{lem:difference}
For every $q\ge1$ a dense open of $X^n$ maps under $[q]\delta$ into $Y_q\setminus E(Y_q)$.
The complement is closed and has bounded complexity for fixed family, $a,e,n,q$. One can
impose the conclusion for finitely many $q$ simultaneously.
\end{lem}
\begin{proof}
By Lemma~\ref{lem:exceptional} and the incidence construction the assertion can be tested
after descent to a finitely generated field and extension to $\C$. If every tuple is
exceptional, there is a positive-dimensional abelian subvariety $H\subset B^{n-1}$ such that
\[
                       [q]\delta(X^n)+H\subseteq Y_q .
\]
Indeed the condition $z+H\subseteq Y_q$ is closed in $z$ for fixed $H$. There are only
countably many $H$ over $\C$, and $X^n$ cannot be covered by countably many proper closed
subsets. Since $[q]H=H$, the irreducible set $\delta(X^n)+H$ lies in the finite union of
translates of $Y$ by $q$-torsion points. For one torsion vector $\tau$ we therefore have
\[
                        \delta(X^n)+H+\tau\subseteq Y .
\]

Fix $h\in H$. Set $u_1=0$, $(u_2,\ldots,u_n)=h+\tau$ and $X_i=X+u_i$. By \eqref{eq:preimage},
\[
                           X_1\times\cdots\times X_n\subseteq I .
\]
For cycles containing none of the $X_i$, the incidence with this product has dimension at most
\[
                   \dim\mathcal P+n(a-1)<na .
\]
Indeed each individual intersection has dimension at most $a-1$. A dense set of tuples must
therefore be covered by cycles containing one of the $X_i$. Such a cycle has the same
dimension and degree as $X_i$, so it equals $X_i$ with multiplicity one. There is no degree
left for another component. Consequently the product lies in $\bigcup_i X_i^n$, and by
irreducibility in one $X_i^n$. All the $X_i$ are equal.

As $h$ was arbitrary, every coordinate projection of $H$ lies in a translate of the finite
stabilizer of $X$. This contradicts $\dim H>0$. The closed construction of
Lemma~\ref{lem:exceptional} gives the uniform complexity assertion. Finite intersections of
the resulting dense opens are dense.
\end{proof}

\section{The division-hull bound}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Work with each geometric component that meets $\Gamma$ and translate it by the negative of a
point in the intersection. This does not change the subgroup. For a positive-dimensional
component, pass to its generated abelian subvariety by Lemma~\ref{lem:generated}.
Lemma~\ref{lem:kstar} defines the latter over $K_*$. Thus we may work with a bounded ambient
subquotient $B=A_1/H$ defined over $K_*$, a geometric integral $X$ of bounded degree in $B$,
and the group $\Lambda$ of Section~\ref{sec:constants}. We induct on $\dim X$. A point
requires at most one coset.

\paragraph{Quotients and their fields of definition.}
If the connected stabilizer is positive-dimensional, it is defined over $K_*$ by
Lemma~\ref{lem:kstar}. Pass to its quotient and the image of $\Lambda$. The dimension of the
subvariety decreases. The preimage of a coset in the projected variety is a coset in $X$
because the quotient has connected kernel and $X$ is its full inverse image.

This operation preserves the required boundedness over $K_*$ even when the parameter of $X$
is not $K_*$-rational. In the geometric family of pairs $(B,X)$, the connected stabilizers
have only finitely many Hilbert polynomials by stratification. Parameterize the subgroup
alone in the corresponding relative Hilbert schemes of $B$, restricting to smooth connected
subgroups. The resulting parameter is $K_*$-rational because the subgroup is. Construct the
quotient families and their embeddings there. The images of geometric $X$ are of bounded
degree by proper image and stratification on the joint parameter space. The same argument
treats subsequent quotients. Each quotient is still a subquotient of $A$.

\paragraph{Bounding conjugates.}
Suppose the stabilizer is finite. Use \eqref{eq:incidence} with $m=n-1$. For $\mathbf x\in
(X(\Kb)\cap\Lambda)^n$ put $z=\delta(\mathbf x)$. If $z\notin E(Y)$, every $K_*$-conjugate
$z'$ belongs to $Y\setminus E(Y)$, and $z'-z$ is torsion since a positive multiple of $z$ is
rational over $K_*$. The rank-zero case of \cite[Theorem~1.1]{GGK} applied to the components
of $Y-z$ bounds the number of such differences by a constant $s$ independent of $r$. A
positive-dimensional coset in the cover of $Y-z$ cannot contain $z'-z$, since its translate
would put $z'$ in $E(Y)$. The degrees and the number of components of $Y$ are uniformly
bounded. Proposition~\ref{prop:multiplier} now gives a single integer $N$ for which
\eqref{eq:multiplier} holds for every such $z$.

\paragraph{Two open conditions.}
Use the dense open $O\subset X^n$ given by Lemma~\ref{lem:difference} for $q=1,N$. Its
defining conditions are
\begin{equation}\label{eq:both}
           z\notin E(Y),\qquad [N]z\notin E(Y_N).
\end{equation}
The first was used to bound the orbit. The second is needed to apply
Proposition~\ref{prop:count} on $Y_N$, since a different branch of the image under an isogeny
may put $[N]z$ on a coset. The variety $Y_N$ belongs to a bounded family over $K_*$ for the
fixed $N$. Moreover $[N]z\in\Lambda^m$. Consequently the number of possible vectors $z$ on
the open \eqref{eq:both} is at most
\begin{equation}\label{eq:good}
                       N^{2gm}c_1^{\,1+r}.
\end{equation}
Here $N^{2gm}$ bounds the number of points above any value under $[N]$ on $B^m$.

\paragraph{One slice and the induction.}
Write $S=X(\Kb)\cap\Lambda$. If $S$ is nonempty and $S^n$ misses $O$, Lemma~\ref{lem:cut}
applied over $\Kb$ places $S$ in a proper cut of uniformly bounded degree. Otherwise, for
$S\ne\varnothing$ choose one tuple in $S^n\cap O$ and fix its first $n-1$ entries. The
remaining entry maps injectively to the difference vector $z$. Hence \eqref{eq:good} bounds
the number of remaining entries that give a tuple in $O$. Count these as point cosets. All
other entries lie in the closed complement of $O$ on this single slice. The chosen tuple
makes that complement proper and its degree bound is independent of $r$.

In both cases apply induction to the geometric components of the proper cut. No bound on
their individual fields of definition is required. The number and degrees of the components
are bounded by B\'ezout in terms of the current family alone. At each level the orbit bound,
the multiplier, and the new families were chosen before the rank-dependent count. There are
at most $g$ dimension drops. Finite sums of bounds $c_i^{\,1+r}$ are bounded by $(\sum
c_i)^{1+r}$. This proves Theorem~\ref{thm:rank} with one $M(g,D,d)$, and hence
Theorem~\ref{thm:zero}.
\end{proof}

The calculation does not give a computable bound on the full division hull. Even in the
trace-zero case that hull contains $A(\Kb)_{\tor}$, and the proof uses a uniform bound for
torsion intersections. The computability of the rational-point bound comes instead from the
finite constructions in Sections~\ref{sec:bounded}--\ref{sec:rational} and the effective
geometric estimate below.

\appendix
\section{An effective curve estimate}\label{sec:jets}

We prove Proposition~\ref{prop:open}. The geometric construction of \cite{Vojta} supplies the
underlying curve inequality by means of Witt jets and dimension descent. We give the
empty-boundary argument here, with the elimination step of \cite{abc}, because the
distinction between an existential degree bound and a computable bound is essential in
Section~\ref{sec:frames}. We need some proper exceptional closed set and do not need to
compute the intrinsic union of all subvarieties failing general type. Our procedure treats
all cuts of a computed degree, regardless of whether they contain any offending curve.

In the appendix $n$ denotes a relative dimension. The letters $d$ and $M$ are local numerical
parameters, independent of those in the main theorems. The input families and all algebraic
searches are over $\Qb$. We allow arbitrary algebraically closed extensions in the assertions
about their geometric fibers.

\begin{prop}[Bounded-degree alternative]\label{prop:cuts}
Let $\mathcal Y\to S$ be a smooth projective family in $\PP^N_S$ over an integral base, with
geometrically integral fibers and geometric generic fiber of general type. Write $H$ for the
relative hyperplane class. After replacing $S$ by a computable nonempty open, there are
computable constants $D\ge1$ and $c>0$ with the following property on every geometric fiber
$Y$. For each nonconstant morphism
$f:C\to Y$ from a smooth projective integral curve, either
\[
                        \deg_C f^*H\le c(2g(C)-2)
\]
or $f(C)$ is contained in the zero set of a form of degree at most $D$ that does not vanish
identically on $Y$.
\end{prop}

A fiber of dimension zero gives this assertion vacuously. Write $n>0$ for the relative
dimension. Sections~\ref{sec:jets}--\ref{sec:deriv} prove the geometric assertion of the proposition.
Sections~\ref{sec:numerical} and~\ref{sec:fixed} make the choices effective and pass from
moving cuts to a single open subset of $Y$.

\subsection{Two gradings on Witt coordinates}

Fix \(m\ge1\), put \(P=p^m\) and take \(W=W_{m+1}\) over an algebraically closed field \(F\)
of characteristic \(p\). Use the usual slot coordinates \(x_0,\ldots,x_m\). Their weights are
\(p^j\), their energies \(jp^j\) for \(0\le j\le m\). For a monomial we sum the weights or
energies of its factors with multiplicity. Thus only the weight counts the zeroth slot. A Witt
sum has slot \(j\) homogeneous of joint weight \(p^j\), as follows from the ghost equations
over the integers. In a product of pure slots \(V^i[a]V^j[b]\) the result in characteristic
\(p\) is \(V^{i+j}[a^{p^j}b^{p^i}]\), zero beyond length. Here \([a]=(a,0,\ldots)\) and \(V\)
shifts right. These are the usual $p$-typical Witt identities. For the product formula one can
compare the ghost polynomials in level $h$ modulo $p^{h+1}$ over the universal integer
polynomial ring, then reduce the resulting slots modulo $p$. Every vector is the Witt sum of
its pure slots. Each product has energy at most \((i+j)p^{i+j}\) in that slot, and sums retain
the bound, since no slot higher than the output level occurs. Consequently slot \(j\) of a
Witt polynomial has energy at most \(jp^j\), with constants taken to have energy zero.

For $i>0$ let $I_i\subset W(R)$ denote the ideal of vectors whose slots below $i$ vanish, for
an $F$-algebra $R$. The product formula gives $I_iI_j\subset I_{i+j}$ and $I_1^{m+1}=0$.
Multiplication by $[u]$ scales the $j$th slot by $u^{p^j}$. We use both identities in the pole
calculation below.

\subsection{The bundle of polynomials on jets}

For a smooth lift of a smooth \(n\)-fold \(Y_p\) over \(W(F)\), use the space of Witt jets,
whose points over any \(F\)-algebra \(R\) are the points on the lift over \(W(R)\). On a
lifted \'etale chart this space is the base chart times affine \(nm\)-space, by unique lifting
across the nilpotent ideal of positive levels. In these coordinates let \(J_t\) consist of
polynomials in the positive slots of energy at most \(t\), with regular base coefficients.
These polynomials form a finite-rank vector bundle on \(Y_p\). Indeed for a regular coordinate
function \(y\) its slot \(j>0\) is
\[
             \sum_i(\partial y/\partial x_i)^{p^j} x_{ij}
                        +Q_j(x_{i\ell},\,\ell<j).
\]
The matrix is computed on the special fiber. For \'etale coordinates introduce auxiliary
equations with invertible auxiliary Jacobian and solve one slot at a time. In length \(j+1\)
the top slot is a square-zero ideal, acted on through the \(p^j\)-th power of the base. This
gives the formula, since inverting the entrywise Frobenius power of the auxiliary Jacobian
uses only base functions. The polynomial bound gives the energy estimate inductively. This
also treats morphisms of smooth lifts. Order multidegrees lexicographically from level \(m\)
down to 1. Replacing a top-level linear term by a lower term lowers this order. The resulting
filtration has factors
\begin{equation}\label{eq:symbols}
               \bigotimes_{j=1}^m\operatorname{Sym}^{u_j}
                   ((F_{\rm abs}^{j})^*\Omega^1_{Y_p/F}),
             \qquad \sum_j jp^j u_j\le t,
\end{equation}
with \(F_{\rm abs}\) absolute Frobenius. Pullback sends polynomials of energy at most \(t\)
into the corresponding bundle on the source.

The coordinate space of jets can have nonlinear transition maps. It is the sheaf of
polynomials of bounded energy that we filter as a vector bundle. The factor in
\eqref{eq:symbols} with all $u_j=0$ consists of functions on the special fiber.

\section{A section with negative twist}\label{sec:negative}

\subsection{Spreading a flag}

Let $Y$ now denote the geometric generic fiber of $\mathcal Y/S$ in characteristic zero. On a
smooth projective modification \(\rho:Y^*\to Y\), choose a complete flag in
\(\rho^*\Omega_Y^1\) with line quotients \(L_1,\ldots,L_n\), resolving the graph of a rational
flag. In additive notation choose
\[
                 d\sum_i L_i=d\rho^* K_Y\sim A+\rho^*H+E
\]
with \(A\) very ample, \(E\) effective and \(d>0\), using bigness. All these data spread,
after a generically finite change of the family parameter if needed. A finite list of data on
the geometric generic fiber is defined over a finite extension of its function field. After
shrinking, the changed parameter covers a dense open, which suffices for a statement on all
its geometric fibers. Descend all data to a finite type model over \(\mathbb Z\), localizing
to preserve projectivity, smoothness, geometric integrality, the flag and relation, and the
birational isomorphism on dense opens. Additional finite data below are treated in the same
way. The original family after base change and shrinking thus factors through this good locus.

In particular, all numerical constants obtained by this finite spreading can be used on a
common open of $S$. If we used a generically finite change, we restrict to an open over which
it is surjective. We can then test a geometric fiber after choosing any point over its
parameter. We will specialize the curve map and this chosen parameter together in
Section~\ref{sec:deriv}.

\begin{lem}\label{lem:negative}
Set \(H_m=\sum_{j=1}^m1/j\), \(M=d(nm+1)/H_m\), \(\lambda=TP\), \(t=M\lambda\), where the
positive integer \(T\) clears the denominator of \(M\). One can fix \(m,T\) independent of
\(p\) so all such reductions with lifts have
\begin{equation}\label{eq:twist}
                   0\ne \sigma\in H^0(Y_p,J_t(-\lambda H)).
\end{equation}
\end{lem}
\begin{proof}
On the reduced \(Y^*\) refine \eqref{eq:symbols} by the flag and twist the pulled back bundle
by \(-\lambda(\rho^*H+E)\). Triangular changes of adapted frames give line quotients indexed
by the monomials \(a=(a_{ij})\) of energy \(\sum_{ij} jp^j a_{ij}\le t\). They are
\[
          \lambda A+\sum_i z_i L_i,\qquad
          z_i=\sum_j p^j a_{ij}-d\lambda .
\]
Put \(u=\sum_i|z_i|/\lambda\). The value of \((h^0-h^1)/\lambda^n\) for each quotient is
\begin{equation}\label{eq:est}
                       A^n/n!+O(\lambda^{-1}+u+u^n).
\end{equation}
The constant depends only on the fixed family and the chosen flag. At zero deviation this is the Hilbert
polynomial and relative Serre vanishing after shrinking. Express each \(L_i\) as a difference
of very ample bundles. Changing a coefficient by one affects \(h^0,h^1\) by at most the sum of
the adjacent cohomology dimensions on a hyperplane section, by the exact restriction sequence.
In dimension \(a\), twists of total absolute coefficient \(b\) in these fixed ample classes
and \(A\) have cohomology \(O((1+b)^a)\) by induction from dimension zero, telescoping from
the structure sheaf. At each depth choose a proper cut for each of finitely many bundles, then
spread these finite choices through depth \(n\) using semicontinuity. Thus the change is
\(O(\lambda u(1+\lambda+\lambda u)^{n-1})\), giving \eqref{eq:est}.

\paragraph{Averaging over monomials.}
With uniform counting measure on the arrays, for fixed \(m\) the coordinates \(jp^ja_{ij}/t\)
converge in moments as \(T\to\infty\) to uniform simplex coordinates, uniformly in \(p\).
Indeed the mesh of the rectangular grid is at most \(m/(MT)\) in every direction, so
normalized Riemann sums converge uniformly. Add one slack coordinate for a total \(N_0=nm+1\).
Represent the simplex vector by \(U_\ell=E_\ell/S\) with independent mean-one exponentials
\(E_\ell\) and \(S=\sum E_\ell\) independent of \(U\) by change of variables. For row \(i\),
put \(b_\ell=1/j\) on that row, zero elsewhere, then subtract \(H_m/N_0\) from every entry.
Thus \(\sum b_\ell=0,\ |b_\ell|\le1,\ \sum b_\ell^2\le\sum_{j\ge1}j^{-2}\). At \(v=\pm1/2\),
\[
  \log\mathbb E\exp(v\sum b_\ell E_\ell)
    =\sum_\ell(-v b_\ell-\log(1-vb_\ell))\le 2v^2\sum_\ell b_\ell^2 .
\]
Hence the \(L^a\) norm of \(\sum b_\ell U_\ell\) is at most \(C_a/N_0\) for each fixed
\(a\ge1\), by independence and \(\|S\|_a\ge N_0\). The limit of \(z_i/\lambda\) in
distribution is \(M\sum b_\ell U_\ell\), so the limiting \(L^a\) norm of \(u\) is at most \(n
C_a d/H_m\). Take \(a=1,n\), first choose \(m\) large, then \(T\) large. The mean of the
expression in \eqref{eq:est} is then strictly positive, since $A^n>0$ is fixed. For a short
exact sequence of bundles the long exact cohomology sequence gives the middle value of
$h^0-h^1$ at least the sum for the two end terms. The excess equals the rank of the connecting
map from the last $H^1$ to the first $H^2$. Thus the long exact sequence makes \(h^0-h^1\)
superadditive along filtrations, hence the twisted bundle has a nonzero section. Multiply by
the section of \(\lambda E\) and descend by \(\rho_*\mathcal O=\mathcal O\) and projection
formula to obtain \eqref{eq:twist}.
\end{proof}

\section{Projection of the high-index locus}\label{sec:index}

For a polynomial \(Q\) on \(W^b\), let \(i_z Q\) be the least weight in \(Q(z+\Delta)\) using
Witt addition, and \(+\infty\) for zero. Indices add under products. For each multi-index
$\alpha$ take the coefficient of $\Delta^\alpha$ in $Q(U+\Delta)$ as a new polynomial in $U$.
Taking this coefficient lowers the index by at most its weight and lowers
the weighted degree bound by that weight. The first assertion follows by expanding with two
increments and associativity, the second by homogeneity.

\begin{lem}[Base projection, after {\cite[Lemma~3.4]{abc}}]\label{lem:index}
Fix positive integers $m,b$ and positive reals $A_0,\delta$. For all sufficiently large
$p$ and every nonzero polynomial $Q$ on $W_{m+1}^b$ of weight at most $A_0P$, the
projections to the zeroth slots of the points $z$ with $i_z Q\ge\delta P$ lie in
the zero set of a nonzero polynomial in $b$ variables. Its degree is bounded in terms
of $m,b,A_0,\delta$ alone.
\end{lem}
\begin{proof}
We induct on \(m\). When $m=0$ one has $P=1$, and $Q$ itself suffices. Remove one final slot
\(y\) at a time.
Its degree \(a\) is at most the current weight bound divided by \(P\), and we will take
\(p>a\). Let \(D\) extract the linear increment in the penultimate slot of the same vector. It
is an invariant derivation of weight \(P/p\), with \(D^p=\partial_y\). Indeed on the last two
slots subgroup its expression in coordinates \(x,y\) is \(\partial_x-x^{p-1}\partial_y\) by
the Witt sum. The \(p\)-th iterate is a derivation, takes \(y\) to \(-(p-1)!=1\), and kills
the other coordinates. Invariance propagates the identity at the origin to the group. The
derivation $D$ preserves the field of rational functions in the
remaining variables and sends \(y\) into that field by triangularity.

Over that field \(Q,DQ,\ldots,D^aQ\) form a basis in degree \(\le a\) in \(y\). A first
dependence would make a smaller span stable by \(D\), so it would contain all
\(\partial_y^jQ\), \(0\le j\le a\), which have distinct degrees. Take the determinant of their
coefficient matrix in powers of \(y\), using the \(D\)-iterate basis. It is nonzero and
independent of \(y\). Adding each positive column times its power of \(y\) into the constant
column exhibits the determinant in the ideal of the iterates. Therefore index falls by at most
\(aP/p\), while degree grows by at most a factor \(a+1\). For a polynomial independent of $y$,
translation of the remaining coordinates is exactly translation on the product in which this
particular Witt vector is shortened by one slot. The index is therefore unchanged by this
projection. In the fixed number \(b\) of eliminations the degree ratios to \(P\) are bounded
recursively by \(A\mapsto A(1+\lfloor A\rfloor)\). Thus large enough \(p\) leaves index at
least \(\delta P/2\).

\paragraph{Shortening all vectors.}
The variables left are now $b$ Witt vectors of length $m$. Raise the resulting polynomial to
\(\lceil2(b+1)/\delta\rceil\), obtaining \(R\) of index at least \((b+1)P\) and degree
\(O(P)\). On the shorter vectors \(U\), write \(R=\sum_I U^I R_I^p\), all entries of \(I\)
less than \(p\). Translate by \(\Delta\) modulo the individual \(\Delta_j^p\). Then each
\(R_I(U+\Delta)^p=R_I(U)^p\). The translated monomials \((U+\Delta)^I\) form a basis over
\(F[U]\), since the coordinate differences are triangular in \(\Delta\) with diagonal one,
preserve the truncation ideal in both directions by Frobenius, and a final ordinary shift of a
truncated monomial basis is triangular. Thus each \(R_I^p\) is a polynomial combination of the
translated coefficients of \(R\) of weights at most \(b(P-1)\), the maximal surviving weight.
It has index at least \(P\). A nonzero \(R_I\) has index at least \(P/p\) and weight
\(O(P/p)\), so induction applies.
\end{proof}

\section{Poles along the ramification divisor}\label{sec:poles}

In the notation of Section~\ref{sec:negative}, we bound denominators uniformly for a finite
projection. We will apply the zero estimate of Section~\ref{sec:index} on the projection
space. Before reduction choose a finite linear projection \(h:Y\to\mathbf P^n\) of degree
\(e\). The projection is given by $n+1$ sections of $H$, so $h^*\OO(1)=H$. It is flat by
smoothness and equal dimension, and generically \'etale. We choose the projection on the
geometric generic fiber and include its definition, degree and generic separability in the
finite data to be spread. Choose a nonzero homogeneous form \(G\) of degree \(a\) on \(\mathbf
P^n\) whose pullback divisor contains the Jacobian divisor \(R\) of \(h\) and the inverse
image of the hyperplane \(x_0=0\). Finiteness lets us take a sufficiently high power of a form
on the image of their union. Spread these choices and the divisor inequality with the earlier
data. We now work on a reduction and its lift.

Take the section $\sigma$ of Lemma~\ref{lem:negative}. Over \(G\ne0\), use the lifted
projection as \'etale coordinates. Translate the affine coordinates by \(n\) Witt variables
\(\Delta\), and expand \(\sigma\) after this translation in the unique formal lift at the
chosen sheet. Identify the translated twist with the original using the action at level zero
of the projective matrix \(x_i\mapsto x_i+\Delta_i x_0\), \(i>0\), fixing \(x_0\). In the
affine frame this is ordinary translation by Witt addition. Write $\sigma_\alpha$ for the
coefficient of $\Delta^\alpha$ in this formal expansion, regarded as a section in the original
coordinates. Its energy in the original jet is at most \(t\), by Witt addition, since base
coefficients and line transport use only level zero.

\begin{lem}\label{lem:denom}
Let $w(\alpha)$ be the weight of the increment monomial, and put $B_1=m+2$, $B_2=3m$.
\begin{enumerate}
\item The coefficient $\sigma_\alpha$ extends to a section of $J_t(-\lambda H+B_1 w(\alpha)R)$.
\item Express $x_0^\lambda\sigma$ generically as a polynomial in the positive slots $\xi$ of
the affine projection coordinates. Its coefficients have poles bounded by $B_2tR$.
\end{enumerate}
\end{lem}
\begin{proof}
Fix the discrete valuation ring \(A\) at a prime divisor of \(Y_p\), with fraction field
\(L\). Use lifted source \'etale coordinates near its center and a target projective chart
containing the center's image. Evaluate at an integral Witt point \(q\) with the prescribed
base, possible by formal \'etaleness. For the first bound use a universal such point by
extending \(A\) to the localization of its polynomial ring in source positive slots at the
prime generated by its uniformizer. This is a discrete valuation ring measuring the minimum
valuation of the polynomial coefficients.

Let \(d\in W(A)\) be the determinant of the local Jacobian at \(q\), \(u=d_0\ne0\) a local
equation for \(R\) up to a unit. The Taylor series for \(h\) in source \'etale displacements
at \(q\) has integral coefficients. Its inverse over \(W(L)\) has homogeneous degree \(\nu\)
denominator dividing \(d^{2\nu-1}\). Indeed the linear inverse has denominator \(d\). A
nonlinear term using \(l\ge2\) inverse parts of total degree \(\nu\) has denominator at most
\(d^{2\nu-l}\) before one final multiplication by the linear inverse. The same bound holds
after any integral substitution with zero constant term. Write \(I\) for the positive-level
ideal, with \(I^{m+1}=0\) by the pure slot product. Since $[u]-d\in I$, expanding
$[u]^{b+m}=(d+([u]-d))^{b+m}$ gives
\[
                          [u]^{b+m}\in d^b W(A)\qquad(b\ge1).
\]

\paragraph{Translation.}
The matrix translation in the chosen projective chart is an integral power series in Witt
displacements with zero constant term, since its chart denominator is a unit at the origin.
Scale each input by the Witt factor \([u]^{B_1}\). Every degree \(\nu\) inverse term now
evaluates integrally since \(\nu B_1\ge 2\nu-1+m\). Precisely, work modulo each power of the
ideal of scalar increment variables. The Witt vectors vanishing at zero form a nilpotent ideal
there by nilpotence at level zero and of \(I\), so the evaluations terminate. Integral inverse
terms give integral translated coordinates and hence a point by formal \'etaleness, compatible
under truncation by uniqueness over \(L\). The induced line transport is integral and
invertible. The scalar coefficient at \(\alpha\) has been multiplied by \(u^{B_1w(\alpha)}\)
by Teichm\"uller scaling. The valuation test above bounds every coefficient of
\(\sigma_\alpha\). Local freeness and normality extend across codimension two.

\paragraph{Change of coordinates.}
Represent \(h(q)\) by integral homogeneous Witt coordinates with one unit. Write \(w\) for the
zeroth slot of its first coordinate and \(a_i\) for the base affine ratios to that coordinate.
At the generic point \(w\ne0\). Replace the homogeneous tuple by
\[
                   ([w],\ [w](a_i,\xi_{1i},\ldots,\xi_{mi})_{i=1}^n),
\]
where the second notation lists \(n\) coordinates, each multiplied by \([w]\). These are
integral over \(A[\xi]\), because the bases are unchanged and positive entries are
\(w^{p^j}\xi_{ji}\). The same unit chart still works, so the displacement belongs to \(I\) and
is integral. The inverse series vanishes in degrees above \(m\). The single factor
\([u]^{3m}\) clears all its denominators. Therefore multiplying the moved source coordinates
by that factor gives integral Witt vectors, including the original integral summands. Each
source slot \(j>0\) has pole order at most \(3mp^j\operatorname{ord}(u)\). In an integral
local frame of the twist the polynomial has energy \(\le t\), hence positive-slot weight \(\le
t\). The base has not moved and \(x_0^\lambda\) is regular. This proves the second bound,
including at infinity.
\end{proof}

\section{Applying a derivative on the curve}\label{sec:deriv}

\begin{proof}[Geometric proof of Proposition~\ref{prop:cuts}]
Fix $m,T$ as in Lemma~\ref{lem:negative}, so $t=MTp^m$. The geometric data, the two pole
constants of Section~\ref{sec:poles} and the ratio $t/p^m$ are fixed independently of the
large prime $p$.

\paragraph{A single polynomial on the projection space.}
Choose \(\epsilon>0\) with \(aB_1\epsilon<1/(2M)\). Over the affine projection take the norm
along \(h\), keeping the variables \(\xi\) fixed, of
\[
                      (h^*G)^{B_2t}x_0^\lambda\sigma.
\]
By Lemma~\ref{lem:denom}(2) its coefficients before norm are sections of \(h^*\mathcal
O(aB_2t)\). The determinant on the finite locally free algebra gives coefficients of the norm
in $\OO_{\PP^n}(eaB_2t)$. It is nonzero by the field norm at the generic point. Dehomogenizing
gives a polynomial on \(W^n\) of weighted degree at most \(e(aB_2+1)t\), counting both the
base and positive slots. Over a geometric point with \(G\ne0\), the \'etale cover splits over
the formal increment ring, by lifting its \(e\) distinct special points. Thus the translated
norm is the product of \(e\) translated series of \(\sigma\) in the affine frame times units.
If one sheet has no nonzero coefficient below weight \(\epsilon t\), the norm has index at
least $\epsilon t$. Here the factors coming from $G$ and $x_0$ have nonzero constant term, and
the norm is evaluated in the same projection coordinates on every sheet.

Apply Lemma~\ref{lem:index} with degree ratio \(e(aB_2+1)MT\) and index ratio \(\epsilon MT\),
independent of \(p\). Homogenize the resulting base polynomial, multiply by \(G\) and pull
back by the linear projection. We get a form of bounded degree \(D\), nonzero on \(Y_p\),
outside whose zero locus every jet admits a nonvanishing \(\sigma_\alpha\) with
\(w(\alpha)<\epsilon t\). Multiplying it by \((h^*G)^{B_1w(\alpha)}\) gives a global section
of \(J_t(-\lambda'H)\) by Lemma~\ref{lem:denom}(1), where
\[
               \lambda'=\lambda-aB_1w(\alpha)\ge t/(2M).
\]

\paragraph{Reduction of an individual curve.}
Take a characteristic-zero curve map in Proposition~\ref{prop:cuts} whose image is
contained in no proper cut of degree at most $D$.
Spread it together with the parameter of its target fiber in the good model over a finitely
generated domain over \(\mathbb Z\). Preserve smooth geometrically integral projective fibers,
the genus, the pullback degree, and the nonexistence of a proper cut of degree at most \(D\)
containing the image. The last condition spreads since for each of the finitely many degrees
the existence of such a form is constructible by projecting the incidence conditions on forms
(vanishing everywhere on a fiber is the complement of existence of a point of nonvanishing).
Shrink to a base smooth over an open of \(\operatorname{Spec}\mathbb Z\) by generic
smoothness. All of the preceding choices can be made over this common model. Its image
contains all sufficiently large primes. Choose such a geometric point over \(\overline{\mathbb
F}_p\) and lift to \(W_{m+1}(\overline{\mathbb F}_p)\) by smoothness, so the entire morphism
lifts.

On the reduced curve choose a point mapping outside the bounded cut and any Witt jet there.
Its image selects a cleared derivative whose pullback is nonzero. By \eqref{eq:symbols} some
filtration factor has a nonzero section on the curve after twisting. Indeed, take the first
subbundle of the filtration containing the section and project to its quotient. For a curve
this factor before twisting is \((\Omega_C^1)^q\) with \(0\le q=\sum_j p^j u_j\le t\).
Nonnegativity of the degree gives
\[
                0<\lambda'\deg f^*H \le q(2g(C)-2).
\]
Hence the curve inequality holds with \(c=2M\) on this curve and, by the preserved numerical data,
in characteristic zero. This proves the bounded-degree alternative, uniformly after shrinking
the original family.
\end{proof}

\section{Computing the degree of the cuts}\label{sec:numerical}

We give the effective part of Proposition~\ref{prop:cuts}. The constants will be computed in
characteristic zero. Specialization to an arbitrarily large prime is only used in the proof
that they work.

\subsection{The geometric data and cohomology error}

Resolve the graph of the rational flag on the geometric generic fiber, embed the resolution
and search successively for $d>0$ until $d\rho^*K_Y-A-\rho^*H$ has a nonzero section. The
divisor of this section is $E$. The linear projection and the auxiliary form $G$ are found by
elimination and checking the divisor inequality. Spread these data over a finite cover of a
dense parameter open. Shrink the original parameter further so that the good open on the
cover maps surjectively onto it. Each search terminates by the existence arguments in
Sections~\ref{sec:negative} and~\ref{sec:poles}.

The implied constant in \eqref{eq:est} can be chosen rational and computed independently of
\(m,p\). Embed by \(A\), compute the Hilbert polynomial and a regularity bound for the
structure sheaf by a homogeneous module resolution. Check the finitely many cohomology
vanishings for regularity and shrink by semicontinuity and flatness. This makes the
zeroth-deviation lower bound \(\lambda^n A^n/n!-C\lambda^{n-1}\) effective for \(\lambda\)
above that bound. Express each \(L_i\) as a difference of two very ample classes, by
searching for embeddings after twisting. Include \(A\) in the resulting finite list. For
each, take a proper hyperplane section and iterate on those sections to dimension zero, using
smoothness or Cartier cuts. Compute a common integer \(H_0\ge1\) bounding all structure-sheaf
cohomology dimensions on this finite tree after shrinking. At dimension zero any twist has
cohomology at most \(H_0\). In dimension \(a\) a twist of total absolute coefficient \(b\)
has all cohomologies at most \(C_a(1+b)^a\) with \(C_0=H_0\), \(C_a=H_0+2C_{a-1}\). Indeed,
telescope in unit steps and bound the cohomology on the divisor in the two adjacent degrees
by induction. Along the path changing \(\lambda A\) to the desired twist take at most
\(2\lambda u\) steps, with total coefficients at most \(\lambda+2\lambda u\). The loss in
\(h^0-h^1\) is bounded by \(8C_{n-1}\lambda u(1+\lambda+2\lambda u)^{n-1}\). Hence use a
computed integer \(C_*\) satisfying
\[
  \lambda^{-n}(h^0-h^1)\ \ge\
       A^n/n!-C_*(1/\lambda+u+u^n).
\]
For example add \(8\cdot4^{n-1} C_{n-1}\) to a large enough Hilbert polynomial error
constant, using \(\lambda\ge1\). The finite conditions used to shrink can equally be checked
on the characteristic-zero parameter first. Spreading the shrink over the integers then
localizing is harmless. A curve in any one characteristic-zero fiber is itself subsequently
spread, and one good prime arbitrarily large is enough. No effective threshold on reduction
primes enters \(D,c\).

\subsection{The choice of length and mesh}

Choose \(m\) by exact simplex integration. On the unit simplex in \(\ell=nm\) variables with
sum at most one set \(v_i=M\sum_j x_{ij}/j-d\). The even moments \(\mathbb E(v_i^{2n})\) are
rational. More precisely, for the uniform probability measure on this simplex,
\[
            \mathbb E x^\alpha=
           \frac{\ell!\prod_{i,j}\alpha_{ij}!}{(\ell+|\alpha|)!}.
\]
Here $v_i$ is the continuous version of $z_i/\lambda$ and at each grid point
$x_{ij}=jp^ja_{ij}/t$ the two quantities agree. By the exponential calculation of
Section~\ref{sec:negative}, \(\sum_i\|v_i\|_{2n}\to0\) as \(m\to\infty\). Search \(m\) until
an upper rational bound \(a\) for this sum satisfies \(C_*(a+a^n)<A^n/(3n!)\). This implies
the same bound for the expected contribution of \(u+u^n\) by the triangle inequality and
monotonicity of probability norms. Choose \(T\) through multiples clearing \(M\) so the grid
version and \(1/\lambda\) together cost less than \(A^n/n!\). For the actual test, the union
of forward grid boxes of points in the simplex contains it and lies in its dilation by
\(1+\ell m/(MT)\). All boxes have equal volume. For any test polynomial \(P=v_i^{2n}\) bound
\(|P|\) and \(\|\nabla P\|_1\) on \([0,2]^\ell\) by coefficient sums with each monomial
replaced by \(2^{\deg}\), denoting the two bounds by \(U,V\). Once \(\ell m/(MT)\le1\) the
normalized mean error is at most
\[
 V m/(MT)+2U((1+\ell m/(MT))^\ell-1).
\]
This follows by integrating over the boxes and bounding the excess volume. Use these upper
moments, \(1/\lambda\le1/T\), and \(T\) larger than the regularity threshold. All tests
terminate by strict inequalities. In particular the actual energy cut \(t=M T p^m\) depends
on the prime but \(M,T\) do not.

\subsection{The projection degree}

In Lemma~\ref{lem:index} let \(b\) be the number of Witt vectors, \(A_0,\delta\) the degree
and index ratios. Define \(D_0(A_0,\delta)=\lceil A_0\rceil\). To obtain \(D_m\), start with
\(A_0\), iterate \(v\mapsto v(1+\lceil v\rceil)\) exactly \(b\) times to obtain \(v_*\), and take
\[
 D_m(A_0,\delta)=D_{m-1}\big(v_*\lceil2(b+1)/\delta\rceil,1\big).
\]
Indeed the coefficient determinant eliminates one last slot with at most that growth and
index loss at most \(\lceil v\rceil p^{m-1}\). With the finite parameters fixed, large \(p\)
retains index at least \(\delta p^m/2\). Raising to the indicated power and extracting a
nonzero coefficient in the basis over \(p\)-th powers costs at most \(b(p^m-1)\) in index
before taking the \(p\)-th root. These are exactly the induction ratios. This argument
requires only \(p\) large, without computing it.

Use \(\epsilon=1/(4aB_1 M)\) in Sections~\ref{sec:poles}--\ref{sec:deriv}, where \(a=\deg
G\), \(B_1=m+2\), \(B_2=3m\), \(e\) the projection degree, and \(b=n\). Take
\[
 D=a+D_m(e(aB_2+1)MT,\epsilon MT),\qquad c=2M .
\]
The bounds at infinity in Lemma~\ref{lem:denom} use an integral homogeneous representative of
the projected jet with preserved base and positive slots scaled by \(w^{p^j}\), where \(w\)
is the zeroth slot of the first homogeneous coordinate. Thus no additional denominator along
infinity occurs. For the derivative bound, the exponent \(2\nu-1+m\le (m+2)\nu\) works in the
inverse series because the positive-level ideal has power \(m+1\) zero. Multiplying the
derivative by \(G^{B_1 w(\alpha)}\) leaves negative twist of magnitude at least
\(\lambda/2\). Taking the norm on the finite flat projection counts a single sheet of high
index, so the bound applies to every lifted source point outside one cut in that reduction.
The cut may vary with \(p\). Only the nonexistence of any degree-\(\le D\)
characteristic-zero cut is spread, a finite constructible condition. On a curve the
positive-slot symbol has exponent \(\sum p^j u_j\le t\) and gives the claimed inequality, as
in Section~\ref{sec:deriv}. Thus these computations require no lift of the resulting
Witt-vector section or of its base locus.

\section{Computing the exceptional open}\label{sec:fixed}

\begin{proof}[Proof of Proposition~\ref{prop:open}]
We convert the bounded-degree alternative to \eqref{eq:curve} by a recursion on incidence
varieties. At each step a computation on the geometric generic fiber is used only after
establishing general type there.

\paragraph{The induction.}
If $Y$ has dimension zero we are done. Resolve $Y$ and keep the isomorphism open. On the
resolution take a very ample bundle equal to the pullback of the original hyperplane bundle
plus a very ample class. Its degree on curves dominates the original one. A curve meeting the
isomorphism open lifts by properness, and images of proper closed subsets of the resolution
are proper closed subsets of $Y$. We can thus take \(Y\) smooth. Process a projective family
\(Z\to S\) with a morphism \(e:Z\to Y\) which is quasi-finite onto its image on the fibers,
meaning \((e,Z\to S)\) is quasi-finite. Initially \(Z=Y\) and \(S\) is a point. We will
compute a finite list of proper closed subsets of \(Y\) and constants so that all curves in
individual fibers projecting nontrivially to \(Y\) satisfy the bound or project into the
union. Work on reduced irreducible components of \(Z\), replacing \(S\) by the closure of the
component image. Induct lexicographically on maximum fiber dimension and then total
dimension. If $e$ is nondominant put its image closure on the list. If the maximum fiber
dimension is zero stop. For a dominant component of generic relative dimension zero with
larger special fibers, first delete the open where all fibers are finite and recurse on the
remainder.

\paragraph{General type on the next parameter space.}
For a dominating integral component of positive relative dimension take a projective
resolution \(R\to Z\) and Stein factorization over the normalizations of the parameter
(equivalently normalize it in the relative algebraic closure of its function field). Over a
computable dense open the resulting \(R\to S'\) is smooth projective with geometrically
integral fibers and \(S'\to S\) is finite. Remove a smaller closed subset of \(S\) to ensure
this over the entire inverse image. The generic fiber is of general type. Indeed \(R\to Y\)
is dominant and the relative map is generically finite onto its image. Pull back a full set
of independent differentials on \(Y\) and complete to a basis on \(R\) by base differentials,
possible since the former span the relative differentials generically. Wedge with the latter,
regular after shrinking, to get a generically nonzero map from the pullback of \(K_Y\) to
\(K_R\). Restriction to the geometric generic fiber gives a nonzero map into its canonical
bundle up to a constant line. A Kodaira decomposition on \(Y\) pulls back with effective part
still effective by dominance and ample part big on the fiber by generic finiteness. Choose a
relative embedding whose bundle dominates \(e^*\mathcal O_Y(1)\) on each fiber, for instance
by a tensor product with that generated bundle. Apply Proposition~\ref{prop:cuts} and shrink
\(S\) again.

\paragraph{All cuts at once.}
There is a dense open \(V\subset Z\) on which the resolution is an isomorphism, all these
parameter conditions hold, and which maps quasi-finitely into \(Y\times S\). Recurse on
\(Z\setminus V\), still projective over \(S\) and of smaller total dimension, retaining the
given quasi-finite property. A fiber curve meeting \(V\) lifts to \(R\), since the parameter
in \(S'\) stays in one finite fiber and the new fiber is proper. Record the constant from
Proposition~\ref{prop:cuts}. Unless the estimate holds, the lift is in a proper cut of degree
at most \(D\) on its fiber. Form the incidence of \emph{all} those cuts over their parameter
space, deleting parameters where the form vanishes identically. Its fibers have dimension
strictly smaller than the old maximum. To retain quasi-finiteness, take its closed proper
image in \(Z\) times the new parameter space over \(S\), using the projective resolution
morphism. Both the fiber dimension decrease and quasi-finiteness on fibers hold for that
image. Recurse on it. Nothing about the unknown union of offending curves needs to be
computed. All quasi-finite and projective conditions are preserved by using the new parameter
space as the base. The induction terminates. On a closed remainder the maximum fiber
dimension does not increase and the total dimension drops. On the image of the cut incidence
the maximum fiber dimension drops, even if the new parameter space is larger. Remove the
finite union of recorded proper closed subsets and take the maximum of the recorded constants
and one. This proves the lemma. A curve contained in an omitted set at an intermediate step
is processed by the corresponding closed remainder before the conclusion.

The same proof is uniform over algebraically closed extensions. The finite algebraic data and
tests commute with extension and each individual curve and morphism spreads over a finitely
generated ring as in Section~\ref{sec:deriv}.
\end{proof}

In particular, for each pointed image $W_n$ in \eqref{eq:record} the algorithm supplies an
open containing no point on a nonconstant rational curve. The input to the computation is the
projective image already found by the terminating search in Proposition~\ref{prop:frame}. All
subsequent cuts and all bounds in the rational-point construction are therefore determined by
finite data over $\Qb$.


\clearpage
\begin{thebibliography}{99}
\raggedright

\bibitem{Abr}
D.~Abramovich, \emph{A high fibered power of a family of varieties of general type dominates
a variety of general type},
\href{https://arxiv.org/abs/alg-geom/9604024}{arXiv:alg-geom/9604024}, Theorems~0.1 and 3.1.

\bibitem{AV}
D.~Abramovich and J.~F.~Voloch,
\href{https://nyjm.albany.edu/j/1996/2-2.pdf}{\emph{Lang's conjectures, fibered powers, and uniformity}},
New York J. Math. \textbf{2} (1996), 20--34.

\bibitem{Cap}
L.~Caporaso, \emph{Remarks about uniform boundedness of rational points over function fields},
\href{https://arxiv.org/abs/math/0004078}{arXiv:math/0004078}.

\bibitem{Conrad}
B.~Conrad,
\href{https://math.stanford.edu/~conrad/BSDseminar/refs/Kktrace.pdf}{\emph{Chow's $K/k$-image and $K/k$-trace, and the Lang--N\'eron theorem}},
Enseign. Math. (2) \textbf{52} (2006), 37--108.

\bibitem{GGK}
Z.~Gao, T.~Ge and L.~K\"uhne, \emph{The uniform Mordell--Lang conjecture},
\href{https://doi.org/10.5802/pmihes.26}{Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{143} (2026), 189--235}.
\href{https://arxiv.org/abs/2105.15085}{arXiv:2105.15085}.

\bibitem{GG}
Z.~Gao and K.~Gu, \emph{Uniformity in rational torsion and small points on abelian varieties},
\href{https://arxiv.org/abs/2608.22285}{arXiv:2608.22285}.

\bibitem{HM}
C.~D.~Hacon and J.~McKernan,
\emph{Boundedness of pluricanonical maps of varieties of general type},
Invent. Math. \textbf{166} (2006), 1--25.
\href{https://arxiv.org/abs/math/0504327}{arXiv:math/0504327}.

\bibitem{Izadi}
E.~Izadi, \href{https://mathweb.ucsd.edu/~eizadi/papers/GeomDed2005-I.pdf}{\emph{Deforming curves in Jacobians to non-Jacobians I. Curves in $C^{(2)}$}},
Geom. Dedicata \textbf{116} (2005), 87--109.

\bibitem{LY}
N.~Looper and J.~W.~Yap,
\emph{Uniform boundedness of small points on abelian varieties over function fields},
\href{https://arxiv.org/abs/2603.23396}{arXiv:2603.23396}.

\bibitem{abc}
OpenAI, \emph{The $abc$ conjecture}, preprint, 11 December 2026.
\href{https://github.com/openai/math/blob/main/preprints/The-abc-conjecture-December-11-2026/build/main.tex\#L1161-L1276}{Lemma~3.4, projection of points of high index}.

\bibitem{Vojta}
OpenAI, \emph{Vojta's conjecture and strong Bombieri--Lang}, preprint, 11 December 2026.
See the \href{https://github.com/openai/math/blob/main/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/build/main.tex\#L5920-L6252}{construction of the canonical twist} and
\href{https://github.com/openai/math/blob/main/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/build/main.tex\#L6253-L6975}{the uniform bound for log canonical divisors}.

\bibitem{Yu}
J.~Yu, \emph{An explicit uniform Mordell conjecture over function fields of characteristic zero},
\href{https://arxiv.org/abs/2307.02101}{arXiv:2307.02101}.

\end{thebibliography}
\end{document}